\pdfoutput=1

\documentclass[11pt,letterpaper]{article}
\usepackage{researchpreprint}
\RequirePackage{amsmath,amssymb,graphicx,booktabs,microtype,xcolor}
\newcommand{\preprinttitle}[3]{%
  \begingroup\centering
  {\LARGE\rmfamily\bfseries\color{ResearchInk}#1\par}
  \vspace{6pt}{\large #2\par}
  \vspace{2pt}{\small #3\par}
  \vspace{6pt}
  \endgroup}
\usepackage{mathtools,amsthm,array,tabularx}

\hypersetup{
  pdftitle={Sign-Rank of Depth-Two Threshold Circuits: Lower Bounds and
    Sub-Exponential Upper Bounds for Correlated Word Comparisons},
  pdfauthor={Zachary A. Hampton and Bilal Khan},
  pdfsubject={Boolean circuit complexity and deterministic sign-rank}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\THR}{\mathrm{THR}}
\newcommand{\MAJ}{\mathrm{MAJ}}
\newcommand{\TT}{\THR\circ\THR}
\newcommand{\TM}{\THR\circ\MAJ}
\newcommand{\sr}{\operatorname{sr}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\ind}[1]{\left[\,#1\,\right]}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\lean}[1]{{\small\ttfamily\detokenize{#1}}}
\newcommand{\release}{\url{https://github.com/Zollicoff/public-cs-math-results/tree/main/THR2_SignRank}}

\begin{document}

\preprinttitle{Sign-Rank of Depth-Two Threshold Circuits:\\[2pt]
  $2^{\Omega(\sqrt{n\log n})}$ Lower Bounds and Sub-Exponential Upper Bounds
  for Correlated Word Comparisons}
  {Zachary A. Hampton and Bilal Khan}
  {School of Computer Science and Engineering, California State University, San Bernardino\\
   \{Zachary.Hampton, Bilal.Khan\}@csusb.edu}

\begin{abstract}
We construct a polynomial-time Boolean family with balanced deterministic
sign-rank $2^{\Omega(\sqrt{n\log n})}$ at every sufficiently large total
input length $n$. Polynomial-size depth-two
$\mathrm{THR}\circ\mathrm{THR}$ circuits with polynomial-bit integer
weights compute the family. This improves the exponent $n^{1/4}$ of
Chattopadhyay and Mande for explicit sign-rank and for the resulting
separation from $\mathrm{THR}\circ\mathrm{MAJ}$. Their construction uses
a linear-size decision list of equalities. Our exponent is optimal up to
constants for thresholds of polynomially many $Q$-ary equalities whose
conjunctions have height $h$ with $h\log_2 Q\le\lfloor n/2\rfloor$.
The lower bound combines a signed measure on agreement sets with
polynomial evaluation over a prime-power ring. For correlated tests we
give a separate upper bound by branching on symbols and charging the
unary constraints created by fixing an endpoint of a difference.
A real threshold of polynomially many comparisons of polynomial-length
binary words has sign-rank at most $2^{O(n^{2/3}(\log n)^{5/3})}$,
even when bits from either party recur in either word with arbitrary
complements and constants. With one word per party the bound improves
to $2^{O(\sqrt n(\log n)^{3/2})}$. This work relied extensively on AI assistance under human direction.
\end{abstract}

\begin{center}
  \small\textbf{Paper and Lean sources}\\[2pt]
  \release
\end{center}

\section{Introduction}\label{sec:intro}

How much real dimension is needed to reproduce every answer of a
depth-two threshold circuit by signs of inner products? A single
threshold needs at most two dimensions. Once its inputs are themselves
thresholds, a small circuit can require a large dimension. We give an
explicit example, identify an equality representation in which its
exponent is sharp, and bound the dimension for word comparisons that
can share all their input bits.

Write $s=\floor{n/2}$ and split the $n$ input bits into a row $x$ of
length $s$ and a column $y$ of length $n-s$. This is our balanced
partition. We use $+1$ for acceptance and $-1$ for rejection. For a
finite sign matrix $F$, its \emph{deterministic sign-rank} is
\[
 \sr(F)=\min\{\operatorname{rank}_{\R} W:
                   F_{xy}W_{xy}>0\text{ for all }x,y\}.
\]
Equivalently, the entries of $W$ are inner products of row and column
vectors in the indicated dimension, by ordinary rank factorization.
Restricting rows or columns can only decrease sign-rank. We write
$[P]$ for a zero-one indicator and take logarithms to base two unless
we write $\ln$.

A threshold gate tests an affine form against zero. We use zero-one
outputs at the bottom and a strict sign at the top. On a finite domain
a sufficiently small shift of the bias toward the prescribed tie
outcome preserves all nonzero signs and removes ties. Thus the top can
use either convention. A bottom gate compares a row score with a
column score. After the tie adjustment, their difference is a sum
of two matrices of rank at most one.

\subsection{The lower bound and its range of optimality}

\begin{theorem}[Explicit family]\label{thm:lower}
There is a single polynomial-time language with sign matrices $F_n$
and polynomial-size $\TT$ circuits constructible in polynomial time,
using polynomial-bit integer weights and biases, such that for some
absolute $c>0$ and every sufficiently large $n$,
\[
                   \sr(F_n)\ge 2^{c\sqrt{n\log n}} .
\]
For every fixed polynomial bound on the absolute integer bottom weights,
any $\TM$ circuit for $F_n$ requires
$2^{\Omega(\sqrt{n\log n})}$ gates at all sufficiently large lengths.
The top weights in this lower bound may be arbitrary reals.
\end{theorem}

Here $\MAJ$ includes ordinary majority on literals and, more generally,
thresholds with polynomially bounded integer input weights. This
distinction between the \emph{value} and the \emph{bit length} of a weight
matters. \citet{CM22} obtained sign-rank $2^{\Omega(n^{1/4})}$ and
the corresponding $\TT$ versus $\TM$ separation with a linear-size
decision list of equalities and a linear-size $\TT$ realization.
Theorem~\ref{thm:lower} raises both exponents to $\sqrt{n\log n}$
using a polynomial-size circuit. We make no linear-size claim.

A $Q$-ary equality tests $\alpha_i(x)=\beta_i(y)$ for labels in a
common alphabet of size $Q$. Let $S(x,y)\subseteq[M]$ be the agreeing
indices of $M$ such tests, where $[M]=\{1,\ldots,M\}$. A
\emph{region} is the set of pairs satisfying a conjunction of tests,
including the whole domain for the empty conjunction. The
\emph{height} $h$ of the family of regions is the largest number
of strict decreases in a chain
of distinct regions starting at the whole domain. Include the empty
region if a conjunction defines it.

\begin{theorem}[Equality height]\label{thm:height}
For $n,M\ge1$, a real threshold of $M$ such equalities has sign-rank
$r$ satisfying, with $B=(2M+2)^{h+1}$,
\[
       r\le\min\{1+MQ,\ B\ceil{8B^2(n+2)\ln 2}\}.
\]
In particular $r\le 2^{O(\sqrt{n\log n})}$ if $M$ is polynomial in $n$
and $h\log Q\le s$. The family of Theorem~\ref{thm:lower}
admits such a representation at every sufficiently large length.
\end{theorem}

The first bound uses the rank of the equality indicators themselves.
For the second, short chains let us expand the
\emph{output sign} as an integer combination of conjunctions with
controlled total weight. Approximating each conjunction then suffices,
regardless of the original threshold margin. Section~\ref{sec:height}
proves the upper bound. Sections~\ref{sec:measure}--\ref{sec:circuit}
construct the matching example. Its key ingredient is a threshold on
sets of agreements for which two signed contributions almost cancel
on every event of the form $S\supseteq T$. These events index the
eigenvalues in the lower-bound argument.

\subsection{Correlated tests}

Successive prefixes of two words can give a very tall chain over a
large alphabet. To take advantage of shared digits, we use a different
description. Fix finite row and column sets. A row carries $d$ symbols
$z_i(x)\in\Z/q\Z$ and $R$ real features $\phi_t(x)$, including the
constant one. Each column has a strict score
\begin{equation}\label{eq:systems}
       \sum_{\nu=1}^{M} b_{\nu,y}(x)\ind{E_{\nu,y}(z(x))},
       \qquad b_{\nu,y}\in\operatorname{span}_{\R}\{\phi_1,\ldots,\phi_R\}.
\end{equation}
Each $E_{\nu,y}$ is a conjunction of arbitrarily many pins $z_i=a$
and differences $z_i-z_j=a$. Empty conjunctions are allowed. The
column chooses the systems, the constants and the coefficients in
each linear combination. The symbols and features must be common to
all columns.

\begin{theorem}[Systems of equations]\label{thm:systems}
Let $M,d,R\ge1$, $q\ge2$ and $A=1+\floor{\log M}$. The sign matrix
of \eqref{eq:systems} satisfies
\begin{equation}\label{eq:bound}
        \sr(F)\le R\sum_{j=0}^{\min(d,D)}\binom dj q^j
                  \le R(1+dq)^D .
\end{equation}
One can take $D=76\ceil{(dA)^{2/3}}$ in general and
$D=4\ceil{\sqrt{dA}}$ for pins alone.
\end{theorem}

If there are no symbols, or if the alphabet is a singleton, the $R$
features suffice. We use the integer $A$ so $M<2^A$ and
$A\le\log(2M)$. The proof in Section~\ref{sec:systems} constructs a
different tree for each column. At a query, one default value costs
no additional degree in the witness. Choosing the default requires
care, since only demands responsible for the query should vote.

\begin{theorem}[Correlated word comparisons]\label{thm:words}
Consider a real threshold of polynomially many strict or weak
comparisons of unsigned binary words of polynomial length. Every
digit can be a constant, a bit from either party or its complement,
with arbitrary repetitions and overlap. The balanced sign-rank is
at most
\[
           2^{O(n^{2/3}(\log n)^{5/3})}.
\]
If each comparison has one word per party, the bound improves to
$2^{O(\sqrt n(\log n)^{3/2})}$.
Conversely, if $\log\sr(F)=\Omega(n)$, every representation
\eqref{eq:systems} with polynomial $q,R,M$ requires
$d=\Omega(n^{3/2}/(\log n)^{5/2})$ common row symbols.
\end{theorem}

Section~\ref{sec:words} proves the theorem and gives an Inner Product
check. Throughout, each polynomial budget is fixed before taking the
input length large. All eventual conclusions use all sufficiently
large lengths for those budgets.

\subsection{Relation to earlier work}

The study of bounded-depth threshold circuits includes the lower bounds
of \citet{HMPST93}. Our proof uses the geometric normalization underlying
\citet{Forster02} and the idea of pairing a sign witness with a
spectrally small matrix, as in the sign-rank method of \citet{RS10}.
The use of a strict sign to combine real-valued representations also
arises in the intersection theorem of
\citet{BRS91,BRS95}. Here we can give one branch an arbitrarily large
scale on a finite set of rows.

In probabilistic sign-rank a distribution of low-rank witnesses need
only give the right sign with high probability at each fixed entry
\citep{AW17}. For our family a direct fingerprint argument gives
polynomial probabilistic sign-rank even at inverse-polynomial error
(Section~\ref{sec:circuit}). Theorem~\ref{thm:lower} thus sharpens the
explicit deterministic versus probabilistic sign-rank separation
within polynomial-size $\TT$.

For Inner Product, \citet{HK26} and Anthropic note 000146
\citep{Claude26} already establish unconditional $2^{\Omega(n^{1/4})}$
gate lower bounds for general real-weight $\TT$ via
magnitude-controlled probabilistic sign-rank. Our Inner Product
corollary serves only as a check on the deterministic upper bounds
for the specified representations. We do not establish a universal
sub-exponential deterministic sign-rank bound for arbitrary linear
forms at the bottom of $\TT$, even with polynomial-bit weights.
We also do not prove $\mathsf{NEXP}\not\subseteq\mathsf{P/poly}$.

\section{The height of equality conjunctions}\label{sec:height}

First consider why equalities suffice to describe arbitrary bottom
gates. Write one gate as $[u(x)\ge v(y)]$. Order the combined list of
row and column scores, placing columns before rows within a tie, and
break remaining ties arbitrarily. For a strict comparison reverse the
party order in a tie. Each item now has a distinct binary rank of
length $\ceil{\log(2^s+2^{n-s})}=O(n)$. The row wins exactly when the
first differing bit of the ranks is one on the row and zero on the
column. At each position compare the preceding prefixes for equality,
giving a row with an incorrect next bit a special invalid label and
a column with an incorrect next bit a different invalid label.
Neither label is a legal prefix. The sum of these equality indicators
is the gate value, since the winning alternatives are disjoint.
This representation by itself gives no useful joint bound on the
alphabet and height.

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:height}]
Each equality matrix is the sum over $Q$ labels of the outer product
of the corresponding two label indicators. The strict affine score
therefore has rank at most $1+MQ$.

For the second bound write $\mathcal D$ for the distinct regions,
ordered by inclusion. Let $D_w$ be the intersection of tests true at
a pair $w=(x,y)$, with the empty intersection interpreted as the full
domain. A region contains $w$ if and only if it contains $D_w$.
In particular, the individual tests containing $D_w$ recover $S(w)$,
so the output sign is a well-defined function $g(D_w)$. Put $g=0$
on unused regions. In decreasing inclusion order set
\[
          c_D=g(D)-\sum_{E\supsetneq D}c_E .
\]
The coefficients are integers and
\begin{equation}\label{eq:inversion}
               F(w)=\sum_{D\in\mathcal D}c_D\ind{w\in D}.
\end{equation}
Expanding the recursion for $c_D$ gives one term of absolute value
at most one per strict chain beginning at $D$ and going upward,
including the one-element chain. Thus $\sum_D|c_D|$ is at most the
number of nonempty strict chains.

Read a chain from largest region to smallest. Starting at the whole
domain, impose the defining tests of each successive region one by
one, skipping redundant tests. This reaches that region because it
is contained in the current one. Record the indices of the strict
refinements and mark the visited states that belong to the chain,
including the initial state if appropriate. The record recovers the
chain and has at most $h$ indices. Consequently
\begin{equation}\label{eq:chain}
      \sum_D|c_D|
       \le 2\sum_{j=0}^{h}(2M)^j
       \le (2M+2)^{h+1}=B .
\end{equation}
The last inequality follows by induction using the recurrence
$C_{h+1}=2+2MC_h$ with $C_0=2$ for the middle expression.

Each region is equality of two tuples of labels. Assign an independent
fair sign to each possible tuple, using the same assignment on both
sides. The product of the row and column signs has rank one, is always
one on an equal pair and is a fair sign on an unequal pair.
Take the average of $K=\ceil{8B^2(n+2)\ln 2}$ independent copies.
For any one unequal pair the probability that the absolute average
exceeds $a>0$ is at most $2\exp(-Ka^2/2)$. Indeed a fair sign
$\xi$ has $\E e^{t\xi}=\cosh t\le e^{t^2/2}$ by the series expansion.
Apply Markov's inequality at $t=a$ to the exponential of the sum
and to that of its negative. At $a=1/(2B)$ a union bound over $2^n$
pairs gives failure probability at most $1/2$. Fix a successful
assignment separately for each needed region.

Replacing the indicators in \eqref{eq:inversion} by these fixed
averages changes each entry by at most $1/2$, by \eqref{eq:chain}.
At most $B$ coefficients are nonzero by integrality. The resulting
single strict witness has rank at most $BK=O(nB^3)$.

For polynomial $M$, the two estimates imply
\[
      \log r\le O(\log n)+\min\{\log Q,O(h\log n)\}.
\]
For nonnegative $a,b$ we have $\min\{a,b\}\le\sqrt{ab}$.
The hypothesis $h\log Q\le s$ gives the stated exponent, including
when $h=0$ or $Q=1$.
\end{proof}

In particular, $\log r=\Omega(n)$ would require both
$\log Q=\Omega(n)$ and $h=\Omega(n/\log n)$ in any such polynomial
list. The height restriction is substantive. Equality of the first
$i$ bits of two $s$-bit strings, for $1\le i\le s$, gives $h=s$
and a common alphabet of size $2^s$. Every further bit can distinguish
a pair still in the preceding region. In the construction below,
by contrast, agreement at any $H$ positions forces agreement at all
positions. Every strict refinement adds a fresh test, so $h\le H$.

\section{A threshold with small containment sums}\label{sec:measure}

We now construct a sign function $f$ on subsets of $[M]$ and a signed
measure $\Delta$ supported on small subsets. We want $\Delta(S)$
to have the sign of $f(S)$ wherever it is nonzero, with a unit atom
at $\varnothing$, yet to satisfy
\[
       \left|\sum_{S\supseteq T}\Delta(S)\right|\ll1
             \qquad\text{for every }T\subseteq[M].
\]
Section~\ref{sec:lift} explains the spectral role of this condition.
The difficulty already appears at $T=\varnothing$, where almost all
the mass of the unit atom must cancel. We achieve this by sampling
several numbers of data positions. A carry makes the score exactly
one of two opposite values, while the containment probabilities
are nearly the same low-degree polynomials for both choices.

\subsection{A polynomial list of residues}

Take a sufficiently large multiple $d$ of four and put $P=d^d$.
For brevity write $e(t)=\exp(2\pi\mathrm{i}t)$.

\begin{lemma}[Small bias]\label{lem:bias}
One can generate deterministically in time polynomial in $d$ a list
$a_1,\ldots,a_J$ of integers in $[0,P)$, with
$d^{45}\le J\le4d^{48}$, such that for every integer $0<u<P$,
\begin{equation}\label{eq:bias}
          \left|J^{-1}\sum_{j=1}^J e(ua_j/P)\right|\le d^{-8}.
\end{equation}
\end{lemma}

\begin{proof}
For each prime $t\in(d^{22},2d^{24}]$, append the least nonnegative
residues $j t^{-1}\bmod P$ for $0\le j<t$. Since $t>d$, the inverse
exists. To count primes, let $\pi(v)$ be the number up to $v$.
For a positive integer $U$ the product formula gives
$\binom{2U}{U}=\prod_{i=1}^U(U+i)/i\ge 2^U$. Each prime $p$ in
the binomial coefficient contributes at most $2U$ in total. Indeed
its exponent is the sum over $p^a\le 2U$, $a\ge1$, of
$\floor{2U/p^a}-2\floor{U/p^a}\in\{0,1\}$, by counting multiples
in the factorials. Hence $\pi(2U)\ge U/\log(2U)$. With $U=d^{24}$
the interval contains at least $d^{24}/\log(2d^{24})-d^{22}\ge d^{23}$
primes eventually. Multiplying by the minimum block length gives
the lower bound on $J$. The square of $2d^{24}$ gives the upper
bound. Trial division and modular inversion suffice within the time
claimed, since $P$ has $O(d\log d)$ bits.

Fix $u$. Choose the centered representative
$b\equiv-uP^{-1}\pmod t$, $|b|\le t/2$. The integer $(bP+u)/t$
represents $ut^{-1}$ modulo $P$, so the phase increment in this
block is
\[
                  x=(b+u/P)/t \pmod 1 .
\]
If $|b|\le d^9$, the prime $t$ divides one of the $2d^9+1$ nonzero
integers $bP+u$ in this range. Each has $O(d\log d)$ distinct prime
divisors, by its bit length. Even weighting the exceptional primes
by their block lengths, their fraction of the list is at most
$O(d^{10}\log d)\,2d^{24}/d^{45}=O(d^{-11}\log d)$.

Otherwise the distance of $x$ to an integer is at least
$(|b|-1)/t$, since the distance for $b/t$ is $|b|/t$ and the shift
is less than $1/t$. Geometric summation gives
\[
  \left|\frac1t\sum_{j=0}^{t-1} e(jx)\right|
       \le\frac{1}{t|\sin\pi x|}
       \le\frac{1}{2(d^9-1)} .
\]
Here $|\sin\pi x|\ge 2\operatorname{dist}(x,\Z)$ by symmetry and
concavity of $\sin(\pi t)$ on $0\le t\le 1/2$. Adding the exceptional fraction gives
\eqref{eq:bias} for all sufficiently large $d$, uniformly in $u$.
\end{proof}

\subsection{Sampling data and carries}

Use the positions $[d]\times[J]$ for data, with the list of
Lemma~\ref{lem:bias} in each group. Add a separate set $C$ of $J$
carry positions, for $M=(d+1)J$ positions in all. Fix a numbering
by $[M]$. The threshold is
\begin{equation}\label{eq:f}
 f(S)=\sgn\left(\frac12+
                \sum_{(i,j)\in S\setminus C} a_j-P|S\cap C|\right).
\end{equation}
It is strict for every subset, with $f(\varnothing)=+1$.

Set $\ell=d/4$ and $\mathcal K=\{d/2,d/2+1,\ldots,d/2+\ell\}$.
For $k\in\mathcal K$ and $z\in\{0,-1\}$ define a nonnegative
measure $\nu_{k,z}$ by the following experiment.
Choose a uniform $k$-subset of the groups and independently choose
one uniform data position in each selected group. Let $X$ be the
ordinary sum of the chosen residues. Give the outcome weight
$P\ind{X\equiv z\bmod P}$. When the weight is nonzero, adjoin a
uniform subset of $C$ of size $c=(X-z)/P$. This is an integer in
$[0,k]$, since $0\le X\le k(P-1)$ and $k\ge1$. The measure on
subsets $S$ is the weighted law after adjoining these carries, with
no renormalization. The score in \eqref{eq:f} is then $1/2+z$.
In particular, the two choices of $z$ put mass on opposite signs.

\begin{lemma}[Common containment polynomials]\label{lem:moments}
For every $T\subseteq[M]$ there is a real polynomial $p_T$ of degree
at most $\ell$, independent of $z$, such that
\[
  p_T(0)=\ind{T=\varnothing},\qquad
  \left|\sum_{S\supseteq T}\nu_{k,z}(S)-p_T(k)\right|
                  \le (d+1)/P
       \quad(k\in\mathcal K,\ z\in\{0,-1\}).
\]
One has $p_\varnothing\equiv 1$.
\end{lemma}

\begin{proof}
Write $b=|T\cap C|$ and $a=|T\setminus C|$. Two required data
positions in a group are incompatible, in which case take $p_T=0$.
If $a+b>\ell$, each specified data position costs a factor at most
$1/J$ conditional on the groups. Given the data and retention, the
probability of hitting all specified carries is zero if $b>c$ and
otherwise at most $(d/J)^b$, since $(c-j)/(J-j)\le c/J$.
The mass is at most
\[
       P(d/J)^{\ell+1}\le 1/P
\]
by $J\ge d^{45}$. Again take the zero polynomial.

Now let $a+b\le\ell$ and let $I$ indicate that the data requirements
are met. Define the polynomial
\[
        G_z(X)=\prod_{j=0}^{b-1}\frac{X/P-z/P-j}{J-j}.
\]
On retention this gives exactly the probability of containing all
specified carries, including zero when $c<b$. Off retention it is a
polynomial extension, which permits the identity
\begin{equation}\label{eq:fourier}
  \sum_{S\supseteq T}\nu_{k,z}(S)
       =\sum_{u=0}^{P-1}\E\left[I G_z(X)\,e(u(X-z)/P)\right].
\end{equation}
Indeed the sum of the phases is $P$ on retention and zero otherwise,
by summing a geometric progression.

Condition on the chosen groups. Express $X/P$ as the sum of their
$k$ independent normalized residues, each in $[0,1)$. As a polynomial
in these variables, each factor of $G_z$ has sum of absolute
coefficients at most $(k+b+1)/(J-b)\le1$. The same holds for the
product by the triangle inequality. Any one monomial together with
$I$ depends on at most $b+a\le\ell$ position choices. For $u\ne0$,
each untouched choice contributes an independent phase whose
expectation has absolute value at most $d^{-8}$ by \eqref{eq:bias}.
The other factors, apart from the monomial coefficient, are bounded
by one in absolute value.
Thus all nonzero frequencies together contribute in absolute value
at most
\[
                    P d^{-8(k-\ell)}\le 1/P,
\]
since $k-\ell\ge d/4$.

At frequency zero replace $G_z$ by $G_0$. Each factor changes by at
most $1/P$ and has absolute value at most one, so telescoping costs
at most $b/P$. It remains to compute $\E[I G_0(X)]$ as a function
of $k$. Preselect independent positions $J_i$ uniformly from $[J]$
in \emph{all} groups, independently of the chosen subset, and write
$U_i$ for the indicator of selecting group $i$. Now
$X=\sum_i U_i a_{J_i}$ and a data requirement $(i,j)$ contributes
$U_i[J_i=j]$. Expand the product and use $U_i^m=U_i$ for integers
$m\ge1$. Every term involves at most $a+b$ distinct group indicators.
For $v$ distinct specified groups the mean of their product is
\[
                  \frac{\binom{k}{v}}{\binom{d}{v}},
\]
by counting the subsets containing them. The numerator is a polynomial
in $k$ of degree $v$, using the falling factorial divided by $v!$.
All remaining position averages are independent of $k$. This defines
$p_T$ also at $k=0$, where no group is selected. If $a>0$, the
indicator vanishes there, and if $b>0$, the factor with $j=0$
vanishes there. For $T=\varnothing$ the entire product is one.
\end{proof}

\subsection{Choosing the signs by interpolation}

\begin{lemma}[Signed measure]\label{lem:delta}
For $f$ in \eqref{eq:f} there is a real signed measure $\Delta$
supported on sets of size at most $2d$, with
$\Delta(\varnothing)=1$ and $\Delta(S)f(S)\ge0$ for every $S$.
It satisfies
\begin{equation}\label{eq:delta}
 \|\Delta\|_1\le 1+2e^{2d},\qquad
 \max_T\left|\sum_{S\supseteq T}\Delta(S)\right|
                   \le (d+1)e^{2d}/P ,
\end{equation}
where $\|\Delta\|_1=\sum_S|\Delta(S)|$.
\end{lemma}

\begin{proof}
For $k\in\mathcal K$ put
\[
       c_k=\prod_{\substack{j\in\mathcal K\\j\ne k}}\frac{j}{j-k}.
\]
Every polynomial $p$ of degree at most $\ell$ satisfies
$p(0)=\sum_{k\in\mathcal K}c_kp(k)$. Indeed the polynomial
$\sum_k p(k)\prod_{j\ne k}(t-j)/(k-j)$ agrees with $p(t)$ at
$\ell+1$ nodes and has degree at most $\ell$, so the difference
vanishes identically. For $k=d/2+i$ the absolute denominator in
$c_k$ is $i!(\ell-i)!$ and the numerator is at most $d^\ell$.
Thus
\[
        \sum_k |c_k|\le \frac{(2d)^\ell}{\ell!}\le e^{2d}.
\]
Choose $z_k=-[c_k>0]$ and define
\[
               \Delta=\delta_\varnothing-
                              \sum_{k\in\mathcal K} c_k\nu_{k,z_k}.
\]
The sign of $-c_k$ agrees with that of $1/2+z_k$ in every summand.
Each sampled set has between $k$ and $2k\le 2d$ positions, so the
unit atom stays intact. By Lemma~\ref{lem:moments} with $T=\varnothing$
each nonnegative measure has mass at most two. This gives the first
bound of \eqref{eq:delta}. For any $T$ the polynomial parts in the
containment sum cancel the contribution $[T=\varnothing]$ of the
unit atom, by interpolation at zero. The sum of the absolute errors
is at most $(d+1)\sum_k|c_k|/P$.
\end{proof}

\section{From agreement sets to sign-rank}\label{sec:lift}

We first give the finite matrix argument independently of the
parameters of the construction. A family of evaluations is useful
here because prescribing a few agreements leaves all other individual
positions uniform.

\subsection{Evaluation and averaging}

Fix integers $M\ge H\ge2$, a prime $p>M$ and a positive power $Q$
of $p$. Use the ring $\mathcal R=\Z/Q\Z$. On each side index the
inputs by $v\in\mathcal R^H$, interpreted as the coefficients of
$P_v(t)=\sum_{j=0}^{H-1}v_jt^j$. Put $N=Q^H$ and
\[
      S(v,w)=\{i\in[M]:P_v(i)=P_w(i)\text{ in }\mathcal R\}.
\]

\begin{lemma}[Uniform evaluations]\label{lem:eval}
Prescribing values at any $a\le H$ distinct positions leaves
$N/Q^a$ coefficient vectors. In particular, $H$ agreements force
the two coefficient vectors to coincide.
\end{lemma}

\begin{proof}
Extend the positions to a set $U$ of size $H$. Every difference of
two distinct positions is a unit modulo $Q$, because its nonzero
absolute value is less than $p$. For $i\in U$ the polynomial
\[
             \prod_{j\in U\setminus\{i\}}(t-j)(i-j)^{-1}
\]
is one at $i$ and zero at the other positions of $U$. Linear
combinations realize every assignment of values on $U$. There are
$Q^H$ coefficient vectors and equally many assignments, so this
surjection is a bijection. The $H-a$ unspecified values can be
chosen freely.
\end{proof}

For $S\subseteq[M]$ of size at most $H/2$, define the matrix
\[
             A_S(v,w)=\frac{Q^{|S|}}{N}\ind{S\subseteq S(v,w)} .
\]
Each row is uniform on the inputs having all prescribed agreements.
For a real matrix $A$, let $\|A\|_{\op}$ denote its Euclidean operator
norm.

\begin{lemma}[Containment sums control the spectrum]\label{lem:spectrum}
If $\Delta$ vanishes on sets of size greater than $H/2$, then
\[
       \left\|\sum_{|S|\le H/2}\Delta(S)A_S\right\|_{\op}
       \le \max_{T\subseteq[M]}
                    \left|\sum_{S\supseteq T}\Delta(S)\right|.
\]
\end{lemma}

\begin{proof}
The matrices are symmetric, and
\begin{equation}\label{eq:product}
                         A_S A_T=A_{S\cap T}.
\end{equation}
Indeed in entry $(v,w)$ the intermediate polynomial must agree with
$v$ on $S$ and with $w$ on $T$. There are zero choices unless $v,w$
agree on $S\cap T$. Otherwise Lemma~\ref{lem:eval} gives exactly
$N/Q^{|S\cup T|}$ choices, since $|S\cup T|\le H$. Multiplying by
the two normalizations gives \eqref{eq:product}.

These are commuting orthogonal projections. To see directly that
there is a common real orthonormal basis of eigenvectors, split the
space into the image and kernel of the first projection. Symmetry
makes the two spaces orthogonal, and commutation makes both invariant
under every remaining projection. Repeat inside each subspace and
take orthonormal bases at the end.

On any common basis vector the eigenvalues $\lambda_S$ lie in
$\{0,1\}$ and satisfy $\lambda_S\lambda_T=\lambda_{S\cap T}$.
Hence the sets with eigenvalue one are intersection closed. They are
also upward closed among the allowed sets, since $S\subseteq T$ and
$\lambda_S=1$ force $\lambda_T=1$. If this family is nonempty, its
intersection belongs to it and generates it by taking supersets in
range. The eigenvalue of the sum is therefore zero or one of the
claimed containment sums. In an orthonormal basis the norm of a
diagonal operator is the largest absolute diagonal entry.
\end{proof}

\subsection{Normalizing a strict sign witness}

We give the geometric argument in full to specify how the contribution
of the empty agreement constraint will be used. Write
$\langle A,W\rangle=\sum_{i,j} A_{ij}W_{ij}$.

\begin{lemma}[Isotropic normalization]\label{lem:normal}
If an $N$ by $N$ sign matrix $F$ has sign-rank $r$, it has a strict
witness $W_{ij}=u_i^{\mathsf T}v_j$ with unit vectors in $\R^r$ and
\begin{equation}\label{eq:iso}
  \sum_i u_i u_i^{\mathsf T}=\frac Nr I_r,\qquad
  \sum_{i,j}W_{ij}^2=\frac{N^2}{r},\qquad
  |\langle A,W\rangle|\le N\|A\|_{\op}
\end{equation}
for every real $N$ by $N$ matrix $A$.
\end{lemma}

\begin{proof}
When $r=N$, take the row vectors to be the standard basis and the
column vectors to be the columns of $F$ divided by $\sqrt N$.
Suppose $r<N$. Factor a strict witness as $a_i^{\mathsf T}b_j$ in
$\R^r$. Perturb the $a_i$ within the open sets preserving their
signs so every $r$ of them are independent. Inductively avoid the
spans of all subsets of fewer than $r$ previously chosen vectors.
This is possible since a finite union of proper linear subspaces
has empty interior, as is seen by multiplying nonzero linear forms
vanishing on the respective subspaces.

Minimize $\prod_i\|Ta_i\|_2$ over real $r$ by $r$ matrices with
$\det T=1$. To prove attainment, order the transformed vectors by
increasing length and let $C$ be the matrix whose columns are the
original vectors corresponding to the shortest $r$. Their transformed
lengths have product at least $|\det(TC)|=|\det C|$ by
orthogonalization. This is bounded below by a positive constant
$\delta$ over the finitely many possible bases. If the $r$-th length
is $b$, then
\[
      \|T\|_{\op}\le\|TC\|_{\op}\,\|C^{-1}\|_{\op}
                   \le \sqrt r\, b\,\max_C\|C^{-1}\|_{\op}.
\]
The entire product is at least $\delta b^{N-r}$. Thus a sublevel set
bounds $b$ and hence $T$. It is closed in finite dimension, so the
nonempty sublevel set at the identity is compact.

At a minimizer let $u_i=Ta_i/\|Ta_i\|_2$ and normalize $T^{-\mathsf T}b_j$
to get $v_j$. These transformations preserve signs. For any symmetric
$D$, vary $T$ by left multiplication by
$\det(I+tD)^{-1/r}(I+tD)$ for small real $t$. The determinant is
positive near zero with linear term $t\operatorname{tr}D$, by the
permutation expansion. Differentiating the logarithm of the product
of lengths at zero gives
\[
              0=\sum_i u_i^{\mathsf T}D u_i-\frac Nr\operatorname{tr}D.
\]
Testing diagonal and symmetric off-diagonal matrix units yields the
first identity of \eqref{eq:iso}.

In both cases summing $v_j^{\mathsf T}(\sum_i u_iu_i^{\mathsf T})v_j$
over $j$ gives the second identity. For the last, write $U,V$ for
the matrices with rows $u_i^{\mathsf T},v_j^{\mathsf T}$. Applying
Cauchy--Schwarz entrywise, then the operator bound to each column,
gives
\[
      |\langle A,UV^{\mathsf T}\rangle|
       =|\langle U,AV\rangle|
       \le \|U\|_{\mathrm F}\|AV\|_{\mathrm F}
       \le \|U\|_{\mathrm F}\|A\|_{\op}\|V\|_{\mathrm F}
       = N\|A\|_{\op},
\]
where the Frobenius norm is the square root of the sum of squared
entries.
\end{proof}

\begin{lemma}[Agreement lift]\label{lem:lift}
Let $f$ be any sign function of subsets of $[M]$ and $\Delta$ a signed
measure supported on sets of size at most $H/2$. Suppose
$\Delta(\varnothing)=1$ and $\Delta(S)f(S)\ge0$ for all $S$. Then
for $F(v,w)=f(S(v,w))$,
\begin{equation}\label{eq:lift}
    \frac{1}{\sr(F)}
     \le \max_T\left|\sum_{S\supseteq T}\Delta(S)\right|
                              +2\|\Delta\|_1 M/Q .
\end{equation}
\end{lemma}

\begin{proof}
Use $W$ from Lemma~\ref{lem:normal}, with $r=\sr(F)$, and write
$A=\sum_{|S|\le H/2}\Delta(S)A_S$. In row $v$ of $A_S$, each
position outside $S$ is an additional match with probability $1/Q$
by Lemma~\ref{lem:eval}, since $|S|+1\le H$. Thus the probability
of any extra match is at most $M/Q$. Without an extra match,
$\Delta(S)W_{vw}=|\Delta(S)|\,|W_{vw}|$ and
$|W_{vw}|\ge W_{vw}^2$ by the unit vector bound. On an exceptional
pair we can lose at most $2|\Delta(S)|$ relative to this square
bound. Summing over rows and masks gives
\[
 \langle A,W\rangle
 \ge \sum_S|\Delta(S)|\sum_{v,w}A_S(v,w)W_{vw}^2
                          -2N\|\Delta\|_1M/Q
 \ge \frac Nr-2N\|\Delta\|_1M/Q .
\]
The last inequality keeps just the term $S=\varnothing$, whose
averaging matrix has all entries $1/N$. The upper pairing bound in
\eqref{eq:iso} and Lemma~\ref{lem:spectrum} yield \eqref{eq:lift}.
\end{proof}

\section{The explicit circuit and its consequences}\label{sec:circuit}

\subsection{Parameters and the balanced partition}

Use $P,J,M,f$ from Section~\ref{sec:measure}. Take $H=4d$, let
$p$ be the least prime larger than $M$, and take $Q$ to be the least
positive power of $p$ at least $P^2$. For large $M$, the prime count
in Lemma~\ref{lem:bias} with $U=M^2$ gives $\pi(2M^2)>M$. Hence
\begin{equation}\label{eq:Q}
           P^2\le Q<pP^2\le 2M^2P^2,\qquad
           \log Q=2d\log d+O(\log d).
\end{equation}
The evaluation matrix of Section~\ref{sec:lift} uses $M\ge H$ and
the measure of Lemma~\ref{lem:delta} is supported on sets of size at
most $H/2$. For $F(v,w)=f(S(v,w))$, Lemma~\ref{lem:lift} gives
\[
  \frac1{\sr(F)}\le \frac{(d+1)e^{2d}}{P}
                  +\frac{2(1+2e^{2d})M}{Q}
              =O\left(\frac{de^{2d}}{P}\right).
\]
Here $M$ is polynomial in $d$ whereas $P=d^d$. Consequently
$\log\sr(F)\ge d\log d-O(d)$.

\begin{proof}[Proof of Theorem~\ref{thm:lower} and sharpness in
Theorem~\ref{thm:height}]
At total input length $n$, take the largest positive multiple $d$ of
four satisfying
\begin{equation}\label{eq:length}
                     64d^2\ceil{\log d}\le n .
\end{equation}
If there is no such $d$, use the constant positive function. The
left side grows with $d$, and maximality gives
$n<64(d+4)^2\ceil{\log(d+4)}$. In particular
$n=\Theta(d^2\log d)$, $\log n=\Theta(\log d)$ and
$d=\Theta(\sqrt{n/\log n})$ as $n$ tends to infinity.

Use $H$ words of length $w=\ceil{\log Q}$ on each side. From
\eqref{eq:Q},
\[
               2Hw=(16+o(1))d^2\log d
                          \le 64d^2\ceil{\log d}\le n
\]
eventually, so $Hw\le s$ also at odd lengths. For definiteness, use
the constant positive function if the list is empty, if $M<H$, if
the search through $2M^2$ finds no prime above $M$, or if the words
do not fit. All these exceptions disappear for large $n$.

Reduce each unsigned word modulo $Q$ to get one coefficient and
ignore the spare bits. Compute $f$ of the agreement set of the two
polynomials. Restricting each coefficient to its canonical word in
$[0,Q)$ and setting padding to zero recovers the full square matrix
of order $Q^H$. Thus
\[
            \log\sr(F_n)\ge d\log d-O(d)=\Omega(\sqrt{n\log n}).
\]
On the entire padded domain any $H$ matches still force all matches
by Lemma~\ref{lem:eval}. It follows that $h\le H$ and
$h\log Q\le Hw\le s$. This also proves the matching assertion for
the equality bound.

We implement these tests without computing modular arithmetic in
intermediate gates. At position $i$, the difference of evaluations
is congruent to the bit-linear form whose coefficients for bit $b$
of coefficient word $j$ are $2^bi^j$ on the row and $-2^bi^j$ on
the column, for $0\le b<w$ and $0\le j<H$. Replace each signed
coefficient by its least nonnegative residue modulo $Q$. The resulting
ordinary integer form $L_i$ lies in $[0,n(Q-1)]$. Its agreement
indicator is exactly
\begin{equation}\label{eq:hits}
         \sum_{t=0}^{n}
           \bigl(\ind{L_i\ge tQ}-\ind{L_i\ge tQ+1}\bigr).
\end{equation}
Each summand is the indicator of one exact hit, and at most one
summand is nonzero. Substitute \eqref{eq:hits} directly into
\eqref{eq:f}, distributing the signed weights into the top gate.
Doubling the top score makes it an odd integer. The circuit has at
most $2M(n+1)$ bottom gates and one top gate. All weights and biases
use $O(\log Q+\log n)$ bits. In particular the large list is still
polynomial in the input length. Trial division up to the stated
polynomial bounds, modular powering and inversion, and writing the
gates take polynomial time. The exponential sums and signed measure
are used only in the proof.

Finally fix a polynomial bound $W(n)\ge1$ on the absolute integer
bottom weights of a $\TM$ circuit with $m$ bottom gates. Each row
score is an integer in $[-sW(n),sW(n)]$ after moving the bias to
the column. Rows with equal scores induce identical gate rows.
The gate matrix therefore has rank at most $2sW(n)+1$. The strict
top score, including its bias, gives
\[
                \sr(F_n)\le 1+m(2sW(n)+1).
\]
Dividing the sign-rank lower bound by this polynomial factor leaves
$m\ge 2^{c'\sqrt{n\log n}}$ for some $c'>0$. All estimates
hold for every length past a fixed cutoff for the chosen budget.
\end{proof}

\subsection{A probabilistic witness for the same family}

For $0<\varepsilon<1/2$, the $\varepsilon$-probabilistic sign-rank
of $F$ is the least $r$ admitting a distribution on real matrices
of rank at most $r$ such that at each fixed entry $(x,y)$ the
probability of a strict correct sign is at least $1-\varepsilon$.
There is no simultaneous correctness requirement in this definition.

\begin{corollary}\label{cor:prob}
The family of Theorem~\ref{thm:lower} has $\varepsilon$-probabilistic
sign-rank at most $1+M\ceil{M/\varepsilon}$ at every length using
the construction. In particular the probabilistic sign-rank is
polynomial for inverse-polynomial error.
\end{corollary}

\begin{proof}
For each test independently assign each of its labels a uniform
random color among $K=\ceil{M/\varepsilon}$ colors, using the same
coloring on the two sides. Take the doubled score of \eqref{eq:f}
on the resulting color agreements. Each equality of colors has rank
at most $K$ by the rectangle argument in Section~\ref{sec:height},
so every sampled score has rank at most $1+MK$. For a fixed pair,
equal labels always agree and each unequal pair collides with
probability $1/K$. Except with probability at most $M/K$, every
test on that pair is correct, and so is the score's sign.
\end{proof}

The score is an odd integer of absolute value at most $1+2MP$.
The rank estimate by itself gives no polynomial bound on that
magnitude. The same coloring argument applies to the equality lists
of \citet{CM22}. In a list of $M$ tests give test $i$ weight
$2^{M-i+1}$ times its output sign and use the default sign as the
bias. The first satisfied test outweighs all later terms and the bias.
Thus the increase in deterministic sign-rank sharpens this separation
even at the same error requirement. We use this observation only
for the ordinary probabilistic measure.

\section{Branching on systems of equations}\label{sec:systems}

We prove Theorem~\ref{thm:systems}. The number of equations in one
system can be arbitrarily large, and the systems of different columns
need have no relation to one another. The common resource we count
is the number of original row symbols tested in a product.

\subsection{A witness that pays only for nondefault branches}

Say that a row function has degree at most $D$ if it is a linear
combination of terms
\begin{equation}\label{eq:terms}
            \phi_t(x)\prod_{i\in I}\ind{z_i(x)=a_i},
                   \qquad |I|\le D .
\end{equation}
Here degree counts only symbol indicators. Two pins on the same
symbol either collapse to one or give zero. Thus there are at most
$R\sum_{j\le\min(d,D)}\binom dj q^j$ terms. This is at most
$R(1+dq)^D$, since a partial assignment on at most $D$ indices
can be encoded by its index-value pairs in increasing order, padded
to length $D$ with a blank. If each column has such a witness, use
all terms as common row coordinates and the expansion coefficients
as column coordinates. This proves \eqref{eq:bound} once the degree
is established.

Work on one column. A path specifies answers to queries of the form
$z_i$ or $z_i-z_j$ on live indices, with distinct endpoints for a
difference. On a pin answer substitute a constant and remove that
index. On a difference answer $a$ substitute $z_i=z_j+a$ and remove
$i$. At every stage an original symbol is either constant or a live
original symbol plus an offset modulo $q$. Substituting into the
equations therefore preserves their form after moving offsets to the
right, cancelling equal representatives and dropping tautologies.
Discard systems containing contradictions, with their score terms.
The features continue to be functions of the original row. The
new score equals the old one on every row following the path, and
a path has at most $d$ queries.

\begin{lemma}[Default branch]\label{lem:branch}
At a node querying $V$, let $P_a$ have the required strict signs
on rows reaching the node with $V=a$. One can combine these functions
into a witness on the node's rows at a degree cost of zero on a
chosen default edge and at most one on other edges for a pin query,
or two for a difference query.
\end{lemma}

\begin{proof}
Each $P_a$ is defined on the entire original row set. Its signs are
constrained only on its own path. Use zero for an empty branch.
Choose the default $a_0$ and take
\begin{equation}\label{eq:branch}
          P=P_{a_0}+K\sum_{a\ne a_0}\ind{V=a}P_a .
\end{equation}
On a default row this equals $P_{a_0}$. On each other active row
the relevant $P_a$ is nonzero. A single positive $K$ larger than
all applicable ratios $|P_{a_0}(x)/P_a(x)|$ exists by finiteness
and ensures the correct sign. The extra indicator in \eqref{eq:branch}
is a pin or expands as
\[
          \ind{z_i-z_j=a}=
             \sum_{b\in\Z/q\Z}\ind{z_i=b+a}\ind{z_j=b}.
\]
This gives the claimed degree increments by \eqref{eq:terms}.
\end{proof}

At a leaf where each system uses at most $b$ live indices, enumerate
the satisfying assignments separately for each system. Its indicator
is a disjoint sum of products of at most $b$ pins. Multiplying by the
unchanged feature combination and summing gives the exact residual
score at degree at most $b$, even if the systems use different indices.
By induction with Lemma~\ref{lem:branch}, it suffices to bound this
leaf cost plus the nondefault costs along \emph{each} path.

\paragraph{Local voting rule.}
When the frequency of a type of demand triggers a query, take a mode
among exactly the demands counted in that test, with one vote per
counted system. Break ties arbitrarily. For a pair fix a common
orientation before collecting votes, negating the required difference
when reversing endpoints. If there are $v$ votes, a nondefault
answer receives at most $v/2$ of them, since the mode received at
least as many disjoint votes. Thus at least $v/2$ of the voting
systems become inconsistent. Allowing other systems to vote could
reverse the mode even when every counted system demands the same
value.

\subsection{Unary systems}

For pins alone, consolidate repeated pins in a system and discard
inconsistencies. Put $L=\ceil{\sqrt{dA}}$. If $L\ge d$, enumerate
directly. Otherwise call a system long if it involves more than $L$
indices. With $m>0$ long systems, double counting finds an index
occurring in at least $Lm/d$ of them. Query it. Only long systems
containing this index vote. On a nondefault branch at most
$m(1-L/(2d))$ long systems remain. No substitution creates a new long
system, so default branches do not increase this count either.

After $k$ nondefault edges the count is at most
$M\exp(-kL/(2d))$, by $1-u\le e^{-u}$. For
$k=A\ceil{2d/L}$ this is at most $M e^{-A}<1$ since $M<2^A$.
Hence no path needs more than this many nondefault edges, and the
remaining leaf degree is at most $L$. Since $Ad\le L^2$ and $L<d$,
\[
           L+A\ceil{2d/L}\le L+2Ad/L+A\le4L .
\]
This proves the unary assertion of Theorem~\ref{thm:systems}.

\subsection{Packing disjoint consequences}

For the rest of the proof allow differences as well. Put
\[
         L=\ceil{(dA)^{2/3}},\qquad
         \theta=\frac{\sqrt L}{d},\qquad B=\ceil{4\sqrt L}.
\]
If $d\le6L$ or $L<64$, enumeration costs at most $8L$, since
$d\le L^{3/2}$ in the second case. Assume $d>6L$ and $L\ge64$,
so $B\le L$.

In a single consistent system regard differences as edges of a graph
on the live variables. Within a component, choose a root and sum
the signed differences along paths from it. Thus every variable is a
translate of the root, and consistency makes the offsets independent
of the chosen paths. A pin fixes the root and all the other values in
the component. Conversely one can check all edge offsets and pins
against this description, discarding the system if they conflict.
Omit unconstrained singleton components. This reasoning uses only
addition and subtraction, so composite moduli are allowed.

Call a system \emph{large} if it involves more than $6L$ remaining
variables. The number involved cannot increase on substitution.
A pin removes a variable, and a merge can at most replace one endpoint
by one other variable in a system. Thus only systems that were already
large can remain large.

\begin{lemma}[Packing]\label{lem:packing}
Every large consistent system implies at least $2L$ equations, each
a pin or a difference, with pairwise disjoint sets of variables.
\end{lemma}

\begin{proof}
Use one pin for each variable in a fixed component. In every free
component of size $v\ge2$, pair off the variables and use the
implied differences from their offsets. This contributes
$\floor{v/2}\ge v/3$ disjoint equations. Summing over more than
$6L$ variables proves the claim.
\end{proof}

\subsection{Phases and marks}

Start a phase when there are $m>0$ large systems and end it as soon
as fewer than $m/2$ remain large. The parameter $m$ stays fixed
throughout this phase. A \emph{mark} records an implied pin at a
variable in one of the surviving large systems, at most one per
variable per system. Start each phase with no marks.

Each query erases all old marks on the touched variables in all
systems. In a merge, erase marks on \emph{both} endpoints, including
the representative that survives. Implications at untouched
variables persist under restriction. When new pins arise in the third
rule below, count their marks before discarding any departing systems,
including those that immediately become inconsistent. Then remove
the marks of all systems that have departed or ceased to be large.
At a phase boundary erase any remaining marks.

While at least $m/2$ large systems remain, apply the first applicable
rule below.
\begin{enumerate}
\item \emph{Frequent marks.}
If some variable carries at least $\theta m$ marks across systems,
query it. Only these marks vote for the default.

\item \emph{Frequent selected equations.}
If the first rule fails there are fewer than $d\theta m$ marks.
Fewer than $m/4$ systems can have at least $B$ marks, since
$B\ge4d\theta$. Thus at least $m/4$ surviving large systems have
fewer than $B$ marks. In each of these systems select $L$ disjoint
implied equations avoiding all its marked variables.
Lemma~\ref{lem:packing} gives $2L$ disjoint equations, of which
at most $B-1$ meet a marked variable.

Group the selections by type, where a type is a single index for a
pin or an unordered pair for a difference, ignoring the demanded
value. If any type occurs at least $\theta m$ times, query that
symbol or oriented difference. Only the selected equations of that
type vote. Disjointness gives at most one vote per system.

\item \emph{Create marks.}
If both frequency tests fail, fewer than $d\theta m=m\sqrt L$
of the at least $Lm/4$ selections are pins. As $\sqrt L\le L/8$,
at least $Lm/8$ selections are pairs. Counting both endpoints gives
some variable incident to at least $Lm/(4d)$ selected pairs.
Query this symbol with any default. In every selected pair incident
to it, the answer forces a pin on the opposite endpoint. Credit that
pin as a fresh mark in its system, with the timing specified above.
\end{enumerate}

\begin{lemma}[Cost of a phase]\label{lem:phase}
On any path in a phase, the first two rules together have at most
$2/\theta$ nondefault edges. The third rule is used at most
$33d/\sqrt L$ times, counting even its default edges.
\end{lemma}

\begin{proof}
By local voting, a nondefault answer in either of the first two
rules eliminates at least $\theta m/2$ large systems. There are only
$m$ such systems to lose.

To count uses of the third rule, first bound mark loads. Each
participating system had fewer than $B$ marks and receives at most
one by disjointness. Its new mark is fresh because selected equations
avoided marks. Thus every system has at most $B$ marks, including
immediately before a departure. Also each variable carries fewer than
$2\theta m$ marks. Indeed the only increases occur in the third
rule. Just before that rule all loads are below $\theta m$ by failure
of the first test. For any destination, all new marks there come
from the same unordered pair with the queried variable. Failure of
the second test bounds this gain by less than $\theta m$.

There are at most $d$ queries, each erasing old marks at at most two
endpoints. These erasures total at most $4d\theta m$. Each of the
original $m$ systems pays at most $B$ additional erasures, either on
departure or at reset. As the phase begins and ends with no marks,
all the credits, including those followed by immediate departure,
are accounted for. Each use of the third rule creates at least
$Lm/(4d)$ credits, so the number of uses is at most
\[
       \frac{4d\theta m+mB}{Lm/(4d)}
        =\frac{4d(4\sqrt L+B)}{L}
        \le \frac{33d}{\sqrt L}.
\]
The last inequality uses $B\le4\sqrt L+1$ and $L\ge64$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:systems}]
All branches reduce the number of live representatives by one. Thus
the stated choices construct a finite tree, and the preceding
accounting applies separately to every path. If a branch has no
rows, we can still finish the symbolic substitutions for accounting
purposes and use the zero witness there. There are at most $A$ phases, since each completed phase
leaves fewer than half its starting count and $M<2^A$. Once no large
systems remain, use the exact leaf score of degree at most $6L$.
By Lemmas~\ref{lem:branch} and~\ref{lem:phase}, even charging two
pins for every nondefault query gives degree at most
\[
        6L+2A\left(\frac2\theta+\frac{33d}{\sqrt L}\right)
         =6L+\frac{70Ad}{\sqrt L}\le 76L ,
\]
using $Ad\le L^{3/2}$. The common list \eqref{eq:terms} now gives
the general bound.
\end{proof}

\clearpage
\section{Word comparisons and the number of symbols}\label{sec:words}

\subsection{First differences as systems}

\begin{proof}[Proof of Theorem~\ref{thm:words}]
Align the two words by adding leading zeros. Write the digits of
$U,V$ as $u_i,v_i$ for $1\le i\le w$, most significant first.
The identity
\begin{equation}\label{eq:words}
  \ind{U>V}=\sum_{i=1}^w
    \ind{\left(\bigwedge_{j<i}u_j=v_j\right)
                 \land (u_i=1)\land(v_i=0)}
\end{equation}
holds because a winning comparison has a unique first difference.
For a weak comparison add the full equality once. Reversing the
words deals with the opposite order. The same comparison is a single
threshold, since the highest differing positional weight exceeds the
sum of all smaller weights. More explicitly the sign of
$\sum_{i=1}^w2^{w-i}(u_i-v_i)$ decides the order, with zero for
equality. Each digit is affine in the bits and the resulting integer
weights have $O(w+1)$ bits. Subtracting the strict indicator from the
weak indicator gives equality using two gates.

Fix a column. Every digit becomes either a constant or $z_j+a$ modulo
two, where $z_j$ is one of the $s$ row bits and $a$ records a possible
complement. Prefix equality between two such expressions becomes a
pin, a difference, a tautology or a contradiction. Repeated indices
cause no problem because equal representatives cancel. The two
conditions at the first difference are pins or constant truth values.
When there is a word from each party, one digit in every prefix
equation is constant after fixing the column, so only pins remain.

Substitute \eqref{eq:words} and the weak-comparison variant into
the strict top score. Use the empty system for its bias. If $w_t$ is
the aligned length of comparison $t$, this gives at most
$1+\sum_t(w_t+1)$ systems, polynomial in $n$. We have
$d=s$, $q=2$ and $R=1$, with $A=O(\log n)$. By
Theorem~\ref{thm:systems},
\[
 \log\sr(F)\le D\log(1+2s)
     =\begin{cases}
       O(n^{2/3}(\log n)^{5/3}) & \text{in general},\\
       O(\sqrt n(\log n)^{3/2}) & \text{with one word per party}.
      \end{cases}
\]
All alternatives need be disjoint only within the decomposition of
a single comparison. Different comparisons can share any prefixes.

For the converse, if $d>n^2$ the asserted bound on $d$ is immediate.
Otherwise, for fixed polynomial budgets on $q,R,M$ the general
bound gives
\[
        \log\sr(F)
           \le O(\log n)+O\bigl(d^{2/3}(\log n)^{5/3}\bigr).
\]
For $\log\sr(F)\ge c n$ with $c>0$ fixed, the first term is at most
$cn/2$ eventually. Raising the resulting inequality to the power
$3/2$ proves $d=\Omega(n^{3/2}/(\log n)^{5/2})$. The argument applies
at each sufficiently large length where the premise holds.
\end{proof}

\paragraph{Translated digits and extra gates.}
The first exponent also holds when $d=O(n)$ and $q,R,M$ are
polynomial. For example, take words over the ordered representatives
$0,\ldots,q-1$, with each digit after column restriction given by a
column constant or a translate of a shared symbol modulo $q$.
Prefix equalities still have the required form. At the first
difference enumerate the fewer than $q^2$ ordered winning digit
pairs and impose both values as pins or constant tests. This keeps
the number of systems polynomial for polynomially many words of
polynomial length. Additional bottom thresholds with only polynomially
many distinct row level sets \emph{in total} are permitted. Include
the indicators of these sets as shared features. For a fixed column,
each such gate is a sum over its accepting row levels, and its
contribution fits into the coefficient of the empty system.

The first-difference expansion in Section~\ref{sec:height} for general
linear forms uses the bits of ranks of scores. We have no bound of
order $O(n)$ on the number of common symbols needed to describe those
bits by translated digits. This is why the word theorem does not
yield the same conclusion for general bottom gates.

\subsection{Inner Product as a check}

\begin{corollary}[Inner Product]\label{cor:ip}
Let $s=\floor{n/2}$ and let $\mathrm{IP}_n$ have sign
$(-1)^{\sum_{i=1}^s x_i y_i}$, ignoring the spare column bit when
$n$ is odd. Then
\[
       \sr(\mathrm{IP}_n)\ge 2^{s/2},
          \qquad\text{in particular }2^{n/4}\text{ for even }n.
\]
For each fixed polynomial budget, the word comparisons of
Theorem~\ref{thm:words} and the equality representations satisfying
the height condition of Theorem~\ref{thm:height} cannot compute
$\mathrm{IP}_n$ at any sufficiently large length.
\end{corollary}

\begin{proof}
Restrict to the square parity matrix $H$ of order $N=2^s$, fixing the
spare bit if present. Distinct rows have inner product zero by pairing
columns that differ in a bit where the two row labels differ.
Thus $HH^{\mathsf T}=NI$ and $\|H\|_{\op}=\sqrt N$. For the witness
of Lemma~\ref{lem:normal}, with $r=\sr(H)$,
\[
        N^2/r=\sum_{i,j}W_{ij}^2
               \le\sum_{i,j}|W_{ij}|
               =\langle H,W\rangle\le N^{3/2}.
\]
This proves the rank bound. Each indicated upper exponent is $o(n)$,
so for each fixed budget it falls below $s/2$ at every sufficiently
large length. Restricting a spare bit preserves the lower-bound
submatrix. No intersection of independent infinite subsequences is
used.
\end{proof}

This deterministic calculation recovers the familiar Hadamard
benchmark \citep{Forster02}. The general real-weight circuit lower
bounds of \citet{HK26} and \citet{Claude26} use a different measure.
The calculation above makes no new gate lower-bound claim for that
general model.

\section{Machine Verification and Scope}\label{sec:lean}

The accompanying Lean 4.36.0 package contains 10 modules (eight
mathematical modules, an umbrella import and an audit), with 209
theorems and 0 occurrences of \lean{sorry}. It uses \lean{Init} and
no Mathlib or other external packages. The build and
{\small\verb|leanchecker --fresh THR2SignRank|} pass. The dependency audit of
all 174 public theorems reports only subsets of the standard axioms
\lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}.
The release linked on the first page includes the sources, build
commands, declaration map and saved dependency report.

The verified results are finite statements with explicit parameters.
The following guide uses names relative to \lean{THR2SignRank}, with
each additional namespace indicated. Further details on the hypotheses
and modules appear in \lean{Lean4/TheoremMap.md}.

\begingroup
\raggedright
\setlength{\parindent}{1em}
\subsection{Witnesses and the two upper-bound arguments}

\paragraph{Strict witnesses.}
The root declarations \lean{SignWitness}, \lean{RankLE},
\lean{SignRank}, \lean{minimum_rank}, \lean{finite_sign_rank} and
\lean{span_rank} use integer factorizations. Passage to reals and
back is a paper argument. Inclusion gives a real witness. Conversely,
strictness of all finitely many entries is an open condition on the
factor coordinates, so sufficiently close rational coordinates
preserve every sign. Multiplying the two factors by positive common
denominators makes them integral without changing dimension. For
\eqref{eq:systems} one may likewise approximate the common feature
table and all coefficient tables jointly, fixing the indicators and
then clearing their respective denominators. This preserves the list
lengths and the score signs.

\paragraph{Theorem~\ref{thm:height}.}
In \lean{Equality}, \lean{equality_rank} checks the rectangle bound.
The declarations \lean{least_region}, \lean{mobius_inversion},
\lean{recover}, \lean{encode_chain}, \lean{chain_count} and
\lean{coefficient_bound} check inversion and the chain estimate.
The declaration \lean{height_rank} uses supplied integer approximants
of common scale $T$ and uniform error $e$ with $Be<T$.
Here one can take the sums of $K$ rank-one samples, $T=K$ and
$e=\floor{K/(2B)}$. The declarations \lean{geometric_mean} and
\lean{height_tradeoff} give finite logarithmic inequalities. The
ordered list of distinct regions is supplied to the formal statements.
The reduction of arbitrary gates to equality lists, existence of the
approximants by independent signs, exponential tail estimate, union
bound, conversion to asymptotic logarithms and attainment of the
height bound by the constructed family are in prose.

\paragraph{Theorem~\ref{thm:systems}.}
At the root, \lean{basis_pin}, \lean{binomial_truncate},
\lean{binomial_bound} and \lean{feature_rank} check the shared count.
The declarations \lean{default_branch}, \lean{branch_degree},
\lean{difference_cost}, \lean{merge_translation},
\lean{merge_eliminates}, \lean{residual_cost}, \lean{plan_witness}
and \lean{plan_rank} verify the operations and convert a supplied
plan into a witness. The integer version of \eqref{eq:branch} can use
$K=1+\sum_x |P_{a_0}(x)|$. In \lean{Unary}, \lean{score_restrict},
\lean{long_restrict}, \lean{construct_plan}, \lean{system_rank} and
\lean{sqrt_rank} build the unary plan and prove its finite rank bound.
In \lean{Charging}, \lean{local_vote}, \lean{unary_decision},
\lean{unary_steps} and \lean{rounded_unary_degree} give the local
vote and integer contraction estimates. The exponential estimate for
contraction in the text is an alternative real-variable derivation.

For differences, the \lean{Charging} declarations
\lean{disjoint_packing}, \lean{eligible_selection},
\lean{quarter_eligible}, \lean{heavy_decision}, \lean{third_step},
\lean{implied_pin}, \lean{fresh_at_most_one},
\lean{destination_frequency} and \lean{incidence_credit} check the
local choices. The declarations \lean{phase_invariant},
\lean{variable_load}, \lean{departure_charge}, \lean{phase_erasure},
\lean{heavy_steps}, \lean{third_steps}, \lean{phase_count} and
\lean{rounded_pair_degree} check the accounting for legal traces.
The construction from arbitrary pair systems of component offsets,
the consistent restrictions, the tree following the first applicable
rule, and the identification of that tree with the supplied plans
and traces remain in prose. The formal unary proof constructs its
plan directly.

\paragraph{Theorem~\ref{thm:words}.}
In \lean{Words}, \lean{agree_correct}, \lean{prefix_decomposition},
\lean{prefix_count} and \lean{separate_party} check the binary
decomposition. The declarations \lean{positional_threshold},
\lean{two_threshold_equality}, \lean{threshold_realization} and
\lean{strict_ties} check the integer gate identities.
The declarations \lean{rank_bits}, \lean{symbol_converse} and
\lean{symbol_necessity} give finite inequalities for the converse.
Leading-zero alignment, the finite real bias shift, translated
nonbinary digits, extra row features, the polynomial budgets and
the asymptotic exponents are paper arguments.

\subsection{The lower bound and its applications}

\paragraph{Theorem~\ref{thm:lower}.}
In \lean{Bias}, \lean{prime_power_gcd}, \lean{centered_inverse},
\lean{nonzero_numerator}, \lean{residue_sum} and \lean{carry_score}
check the modular arithmetic and the carry identity.
In \lean{Interpolation}, \lean{cardinal}, \lean{interpolate},
\lean{reduce_coefficients}, \lean{vector_count} and
\lean{vandermonde}, together with \lean{Bias.prime_power_vandermonde},
verify the discrete evaluation bijection in Lemma~\ref{lem:eval}.
This modular interpolation is distinct from the real interpolation
of containment polynomials in Lemma~\ref{lem:delta}.

For Lemma~\ref{lem:spectrum}, \lean{Projection} uses integer kernels
$K_S=NA_S$. Its \lean{kernel_formula}, \lean{kernel_symmetric},
\lean{row_mass}, \lean{projection_product}, \lean{union_extension}
and \lean{evaluation_product}, with \lean{Bias.prime_power_projection},
give the scaled product identity $K_SK_T=NK_{S\cap T}$.
The declarations \lean{eigen_meet}, \lean{eigen_upward},
\lean{eigen_principal}, \lean{common_eigenspace} and
\lean{evaluation_eigenspace} check the principal-family description
under the joint eigen-equations.

\endgroup

The following parts of the lower-bound proof are in prose.
\begin{itemize}
\item The prime count and its asymptotics, the exceptional-prime
estimate, the geometric sum and sine bound, and the uniform small-bias
estimate of Lemma~\ref{lem:bias}.
\item The group and carry sampling law, character expansion, moment
and error estimates, real interpolation at zero, signs, support and
total variation of the signed measure in
Lemmas~\ref{lem:moments} and~\ref{lem:delta}.
\item The common real orthonormal eigenbasis and weighted operator
norm, perturbation, compactness, differentiation and normalization,
the extra-match estimate and both pairing inequalities in
Lemmas~\ref{lem:spectrum}--\ref{lem:lift}.
\item The uniform circuit algorithm, modular hit expansion, size and
bit budgets, choice of parameters, padding and eventual quantifiers,
and the conversion to a $\TM$ gate lower bound. The probabilistic
coloring in Corollary~\ref{cor:prob} and the parity calculation in
Corollary~\ref{cor:ip} are also entirely in prose.
\end{itemize}

The package therefore verifies finite components of the arguments.
The full asymptotic lower bound depends on the analytic steps above.
In particular, the matching exponent concerns the stated alphabet
and height restriction. Whether arbitrary polynomial-size $\TT$
circuits have sub-exponential deterministic sign-rank remains open
here, as does the unrestricted Boolean circuit question of a single
$\mathsf{NEXP}$ language exceeding $n^k$ gates at unbounded lengths
for every fixed $k$.

\clearpage
\begingroup
\raggedright
\renewcommand{\bibfont}{\normalsize}
\setlength{\bibsep}{6pt}
\bibliographystyle{plainnat}
\bibliography{references}
\endgroup

\end{document}